\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}

\usepackage{booktabs,tabularx,array,longtable}
\usepackage{float}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{enumitem}

\usepackage{natbib}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\usepackage{algorithm}
\usepackage{algpseudocode}

\hypersetup{
  pdftitle={Counting integers by their powerful part},
  pdfauthor={Mark Kim}
}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{section}{sections}
\Crefname{subsection}{Section}{Sections}
\crefname{figure}{figure}{figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\theoremstyle{definition}

\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}

\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}

\newcommand{\R}{\mathbb{R}}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}

\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\gpf}{P}
\newcommand{\Sq}{\mathrm{Sf}}

\title{Counting integers by their powerful part: exponential and coreful abundant numbers in square-root time}
\author{Mark Kim\\Independent Researcher\\\texttt{m7db@mail.ru}}
\date{December 8, 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $h$ be a multiplicative function with $h(p)=1$ for every prime $p$. Such a function depends only on the powerful part $k$ of its argument $n=km$, where $m$ is the squarefree part coprime to $k$. We use this to count the integers $n\le X$ with $h(n)>2$, $h(n)=2$, or $h(n)\in S$ for any set $S$, by a closed formula
\[
\#\{n\le X:\ h(n)\in S\}=\sum_{\substack{k\le X\ \text{powerful}\\ h(k)\in S}}\ \sum_{f\in\langle k\rangle}(-1)^{\Omega(f)}\,\Sq\!\Bigl(\Bigl\lfloor\frac{X}{kf}\Bigr\rfloor\Bigr),
\]
where $\Sq(z)$ is the number of squarefree integers up to $z$ and $\langle k\rangle$ is the set of integers all of whose prime factors divide $k$. The formula turns a sum over $X$ integers into a sum over about $\sqrt X$ powerful numbers. We prove that it can be evaluated with $O(\sqrt X\log X)$ word operations and $O(\sqrt X)$ memory, using one table of the squarefree counting function up to $\sqrt X$ and a table of the Mertens function up to $\tfrac12\sqrt X$; the standard sieve needs time proportional to $X$. The first ingredient is exact for every $X$; the second reduces the number of explicit nodes at $10^{18}$ from $1.2\cdot10^8$ to $5.7\cdot10^6$. The method applies at once to the exponential divisors $\sigma_e$ and to the coreful divisors $\sigma_c$, for which $\sigma_e(n)/n$ and $\sigma_c(n)/n$ have the required form. We count the exponential abundant numbers ($\sigma_e(n)>2n$) and the exponential perfect numbers ($\sigma_e(n)=2n$), and the coreful abundant and coreful perfect numbers up to $10^{18}$ as well. A second ingredient replaces the enumeration of the leaves of the tree of powerful numbers, which are almost all of its nodes, by prime counting: all children $kp^2$ of a node $k$ with $p>(X/k)^{1/3}$ are leaves whose contributions depend on $p$ only through $\lfloor X/(kp^2)\rfloor$, so they are summed in groups with a table of $\pi$. The program needs $13$ seconds on one core for $10^{18}$ in the exponential case and $50$ seconds in the coreful case, whereas a segmented sieve needs $83$ seconds for $10^{9}$. The new values extend the OEIS sequences A307821, A307822, A308054 and A307961, which stop at $10^{11}$ or $10^{12}$; all known terms are reproduced, and the computation agrees with two independent sieves at $10^6$, $10^8$ and $10^9$. The same algorithm counts the integers with $\sigma_e(n)\ge3n$, $\sigma_c(n)>3n$, $\sigma_c(n)>4n$ and the coreful 3- and 4-perfect numbers up to $10^{18}$, and for the coreful perfect and triperfect numbers it is checked at all $18$ powers of ten through the identity $\sigma_c(n)=\rad(n)\sigma(n/\rad(n))$ and the ordinary perfect and triperfect numbers. We also point out that the value listed for $n=11$ in A308054 is the count up to and including $10^{11}$, not below it.
\end{abstract}



\section{Introduction}\label{sec:intro}

A divisor $d$ of $n=\prod p^{a_p}$ is an \emph{exponential divisor} (or e-divisor) if $d=\prod p^{b_p}$ with $b_p\mid a_p$ for every $p$ \citep{Subbarao}. A divisor is \emph{coreful} if it is divisible by every prime that divides $n$ \citep{Sandor}. Write $\sigma_e(n)$ and $\sigma_c(n)$ for the sums of the exponential and of the coreful divisors of $n$. Both are multiplicative, with
\[
\sigma_e(p^a)=\sum_{b\mid a}p^{b},\qquad \sigma_c(p^a)=\sum_{b=1}^{a}p^{b}.
\]
A number $n$ is \emph{exponential abundant} if $\sigma_e(n)>2n$, \emph{exponential perfect} if $\sigma_e(n)=2n$, and \emph{coreful abundant} or \emph{coreful perfect} under the same conditions on $\sigma_c$. The smallest exponential abundant number is $900=2^2 3^2 5^2$, the smallest coreful abundant number is $72$, and the smallest exponential perfect number is $36$. The OEIS \citep{OEIS} lists these sets as A129575, A308053, A054979 and A307958, and it lists their counting functions at every power of ten as
\begin{center}
\begin{tabular}{ll}
A307821 & exponential abundant numbers below $10^n$, $n\le 11$,\\
A307822 & exponential perfect numbers below $10^n$, $n\le 12$,\\
A308054 & coreful abundant numbers below $10^n$, $n\le 11$,\\
A307961 & coreful perfect numbers below $10^n$, $n\le 12$.
\end{tabular}
\end{center}
Our question is computational:

\begin{quote}
\emph{Given $X$, count the exponential (or coreful) abundant and perfect numbers $n\le X$ faster than by evaluating $\sigma_e(n)$ (or $\sigma_c(n)$) for every $n\le X$.}
\end{quote}

The obvious algorithm sieves $\sigma_e$ over the whole interval and takes time $O(X\log\log X)$ with a segmented sieve and $O(X)$ with a linear sieve \citep{CrandallPomerance}. The answer is a positive fraction of $X$ ($0.10\%$ for exponential abundant, $2.6\%$ for coreful abundant), so there is no hope of a method that is proportional to the size of the output, and the sieve looks close to optimal. It is not. The count can be computed in time about $\sqrt X$.

\subsection*{The idea}

Every integer $n\ge1$ has a unique decomposition $n=km$ with $k$ powerful (every prime dividing $k$ divides it at least twice), $m$ squarefree, and $\gcd(k,m)=1$. The number $k$ collects the primes that divide $n$ at least twice, and $m$ collects those that divide $n$ exactly once. For an exponential divisor a prime $p$ with $p\,\|\,n$ contributes only the divisor $p$ itself, so $\sigma_e(p)/p=1$. For a coreful divisor the same holds, $\sigma_c(p)/p=1$. Hence the ratios
\[
h_e(n)=\frac{\sigma_e(n)}{n},\qquad h_c(n)=\frac{\sigma_c(n)}{n}
\]
are multiplicative functions equal to $1$ at every prime, and
\[
h_e(n)=h_e(k),\qquad h_c(n)=h_c(k)\qquad\text{for } n=km .
\]
The condition $h(n)>2$ is a condition on the powerful part $k$ alone. There are only about $2.17\sqrt X$ powerful numbers up to $X$ \citep{ErdosSzekeres,BatemanGrosswald}, and for each of them the squarefree cofactors $m\le X/k$ coprime to $k$ can be counted in one formula, with no enumeration of the cofactors. This gives the identity displayed in the abstract.

The count of squarefree $m\le y$ coprime to $k$ is $\sum_f(-1)^{\Omega(f)}\Sq(\lfloor y/f\rfloor)$, with $f$ running over the integers composed of primes dividing $k$ (\cref{lem:coprime}). The values $\Sq(\lfloor X/(kf)\rfloor)$ are read from a table when the argument is at most $\sqrt X$, which is the case for almost all pairs $(k,f)$, and are computed from a Mertens table in time $O(z^{1/3})$ otherwise (\cref{lem:big}).

\subsection*{Aggregating the leaves}

Almost every solution node of the tree of powerful numbers is a leaf $kp^2$ with a large prime $p$: at $X=10^{18}$ the algorithm below creates only $4.7\%$ of the $1.21\cdot10^8$ solution nodes explicitly. For a node $k$ and a prime $p>(X/k)^{1/3}$ the number $kp^2$ has no descendants, the cofactor bound $\lfloor X/(kp^2)\rfloor$ is smaller than $p$, so that $p$ does not occur in the cofactors, and $kp^2$ is abundant if and only if $p$ is below a threshold computed from $\sigma(k)$ alone (\cref{lem:leaves}). The contribution of $kp^2$ is therefore $Q(\lfloor X/(kp^2)\rfloor;k)$, a function of $\lfloor X/(kp^2)\rfloor$, which takes at most $(X/k)^{1/3}$ values on the range of $p$. Summing over the primes $p$ with the same value uses two values of $\pi$ per value, read from a bit table of the primes up to $\sqrt{X/4}$. The leaves are never created.

\subsection*{Main results}

For a multiplicative function $h$ with $h(p)=1$ for all primes $p$, and a set $S\subseteq\R$, let
\[
C_h(X;S)=\#\{n\le X:\ h(n)\in S\}.
\]
Let $\Sq(z)=\#\{m\le z:\ m \text{ squarefree}\}$. For a positive integer $k$ let $\langle k\rangle$ be the set of positive integers all of whose prime factors divide $k$, and let $\Omega(f)$ be the number of prime factors of $f$ counted with multiplicity.

\begin{theorem}\label{thm:formula}
For $X\ge1$,
\[
C_h(X;S)=\sum_{\substack{k\le X\ \mathrm{powerful}\\ h(k)\in S}}\ \sum_{\substack{f\in\langle k\rangle\\ kf\le X}}(-1)^{\Omega(f)}\,\Sq\!\Bigl(\Bigl\lfloor\frac{X}{kf}\Bigr\rfloor\Bigr).
\]
\end{theorem}

\begin{theorem}\label{thm:main}
Let $h\in\{h_e,h_c\}$ and $S=(2,\infty)$ or $S=\{2\}$. Algorithm~\ref{alg:main} computes $C_h(10^j;S)$ for all $1\le j\le J$ at once, where $X=10^J$, with $O(\sqrt X\log X)$ word operations on integers of $O(\log X)$ bits and $O(\sqrt X)$ words of memory. The number of nodes visited is at most $\zeta(3/2)\sqrt X$ (the number of explicit nodes at $X=10^{18}$ is $5.7\cdot10^6$ for $h_e$, against $1.21\cdot10^8$ nodes $k$ with $h_e(k)\ge2$), and the number of values of $\Sq$ read from the table is at most $C\sqrt X$ with an absolute constant $C$. The bounds hold for every $X$, with or without the bound test, for the algorithm with exact integers of $O(\log X)$ bits; the C implementation is restricted to $X\le10^{18}$ (\cref{sec:alg}).
\end{theorem}

\begin{theorem}\label{thm:counts}
The numbers of exponential abundant, exponential perfect, coreful abundant and coreful perfect integers up to $10^j$, $1\le j\le18$, are given in \cref{tab:counts}. In particular, there are $1\,043\,673\,568\,622\,069$ exponential abundant and $26\,221\,581\,248\,042\,905$ coreful abundant integers up to $10^{18}$.
\end{theorem}

\Cref{thm:counts} is a computational statement; its status is explained in \cref{sec:verification}.

\begin{theorem}\label{thm:general}
\Cref{thm:formula} holds for every multiplicative $h$ with $h(p)=1$ for all primes $p$. For other such functions the same enumeration applies when the local values $h(p^a)$ can be computed within the word complexity of \cref{thm:main} and a computable bound of the type of \cref{lem:prune} is available; the complexity bound of \cref{thm:main} is established here for $h_e$ and $h_c$. Examples are the number $\tau_e(n)=\prod\tau(a_p)$ of exponential divisors and the number $\prod a_p$ of coreful divisors.
\end{theorem}

\subsection*{Organisation}

\Cref{sec:prelim} fixes the decomposition and the properties of $h_e$ and $h_c$ that the algorithm uses. \Cref{sec:formula} proves \cref{thm:formula}. \Cref{sec:sqf} treats the squarefree counting function. \Cref{sec:alg} gives the algorithm, the bound that ends its loops and the aggregation of the leaves, and \cref{sec:complexity} proves \cref{thm:main}. \Cref{sec:verification} describes the verification, \cref{sec:results} gives the tables and the timings, \cref{sec:thresholds} treats thresholds $t>2$ and the identity for coreful numbers, and \cref{sec:general} proves \cref{thm:general} and explains where the method stops.

\section{Preliminaries}\label{sec:prelim}

An integer $k\ge1$ is \emph{powerful} if $p^2\mid k$ whenever $p\mid k$; $1$ is powerful. Let $\gpf(k)$ be the largest prime factor of $k$, with $\gpf(1)=1$, and $\rad(k)$ the product of the distinct primes dividing $k$.

\begin{lemma}\label{lem:decomp}
Every $n\ge1$ has a unique representation $n=km$ with $k$ powerful, $m$ squarefree and $\gcd(k,m)=1$. Conversely every pair $(k,m)$ of this kind gives an $n=km$ whose powerful part is $k$. The map $n\mapsto k$ is determined by $v_p(k)=v_p(n)$ if $v_p(n)\ge2$ and $v_p(k)=0$ otherwise.
\end{lemma}

\begin{proof}
Given $n$, put $k=\prod_{v_p(n)\ge2}p^{v_p(n)}$ and $m=n/k=\prod_{v_p(n)=1}p$. Then $k$ is powerful, $m$ is squarefree and coprime to $k$. If $n=k'm'$ is another representation, a prime $p$ with $v_p(n)\ge2$ must divide $k'$, because $m'$ is squarefree and coprime to $k'$, and then $v_p(k')=v_p(n)$; a prime with $v_p(n)=1$ must divide $m'$, since a powerful $k'$ cannot contain it exactly once. So $k'=k$ and $m'=m$. The converse is the same argument read backwards.
\end{proof}

Let $h$ be multiplicative with $h(p)=1$ for every prime $p$. Then
\[
h(n)=\prod_{p^a\|n}h(p^a)=\prod_{p^a\|k}h(p^a)=h(k),
\]
and with \cref{lem:decomp}:

\begin{lemma}\label{lem:powerfulpart}
If $h$ is multiplicative with $h(p)=1$ for all primes $p$ and $n=km$ as in \cref{lem:decomp}, then $h(n)=h(k)$.
\end{lemma}

\begin{lemma}\label{lem:local}
For a prime $p$ and $a\ge2$ the local factors $h_e(p^a)=\sum_{b\mid a}p^{b-a}$ and $h_c(p^a)=\sum_{b=1}^{a}p^{b-a}$ satisfy
\[
1<h_e(p^a)\le 1+\tfrac1p,\qquad 1<h_c(p^a)<\tfrac{p}{p-1}.
\]
Moreover $h_e(p)=h_c(p)=1$.
\end{lemma}

\begin{proof}
The terms $b=a$ and $b=1$ are different divisors for $a\ge2$ and give $1$ and a positive number, so both factors exceed $1$. For $h_c$ the sum is $\sum_{i=0}^{a-1}p^{-i}<p/(p-1)$. For $h_e$, the divisors $b<a$ of $a$ give distinct exponents $i=a-b$; for $a=2$ the only one is $i=1$, and for $a\ge3$ every $i\ge2$ because $b\le a/2$ and $a-b\ge a/2>1$. So $h_e(p^a)\le 1+1/p$ for $a=2$, and for $a\ge3$ it is at most $1+\sum_{i\ge2}p^{-i}=1+1/(p(p-1))\le1+1/p$.
\end{proof}

\begin{lemma}\label{lem:mono}
If $k$ and $u$ are powerful and coprime, then $h(ku)=h(k)h(u)\ge h(k)$ for $h\in\{h_e,h_c\}$, with equality only for $u=1$.
\end{lemma}

\begin{proof}
Multiplicativity and \cref{lem:local}.
\end{proof}

\Cref{lem:mono} says that adding a prime power with exponent at least $2$ strictly increases $h$. Hence a powerful number $k$ with $h(k)>2$ has only extensions with $h>2$, and a powerful $k$ with $h(k)=2$ has only extensions with $h>2$ other than itself.

\section{The counting formula}\label{sec:formula}

\begin{lemma}\label{lem:coprime}
Let $k\ge1$ and $y\ge1$ real. The number $Q(y;k)$ of squarefree integers $m\le y$ with $\gcd(m,k)=1$ is
\[
Q(y;k)=\sum_{\substack{f\in\langle k\rangle\\ f\le y}}(-1)^{\Omega(f)}\,\Sq\!\Bigl(\Bigl\lfloor\frac yf\Bigr\rfloor\Bigr).
\]
\end{lemma}

\begin{proof}
Let $r=\rad(k)$. A squarefree $m$ factors uniquely as $m=dm'$, where $d\mid r$ collects the primes of $m$ dividing $r$ and $m'$ is squarefree and coprime to $r$. Conversely every such pair $(d,m')$ gives a squarefree $m$. Therefore for all real $y$
\[
\Sq(y)=\sum_{d\mid r}Q(y/d;k).\tag{1}
\]
Both sides vanish for $y<1$. Put $c(g)=\sum_{fd=g}(-1)^{\Omega(f)}$, where $f$ runs over $\langle k\rangle$ and $d$ over the divisors of $r$. The Dirichlet series of $c$ is
\[
\prod_{p\mid k}\Bigl(\sum_{i\ge0}(-1)^ip^{-is}\Bigr)\prod_{p\mid k}(1+p^{-s})=1,
\]
so $c(g)=0$ for $g>1$ and $c(1)=1$. Using (1) and $\lfloor\lfloor y/f\rfloor/d\rfloor=\lfloor y/(fd)\rfloor$,
\[
\sum_{f\in\langle k\rangle}(-1)^{\Omega(f)}\Sq\Bigl(\Bigl\lfloor\frac yf\Bigr\rfloor\Bigr)
=\sum_{f\in\langle k\rangle}(-1)^{\Omega(f)}\sum_{d\mid r}Q\Bigl(\Bigl\lfloor\frac y{fd}\Bigr\rfloor;k\Bigr)
=\sum_{g\ge1}c(g)\,Q\Bigl(\Bigl\lfloor\frac yg\Bigr\rfloor;k\Bigr)=Q(y;k).
\]
All sums are finite, since the terms vanish for $f>y$.
\end{proof}

\begin{proof}[Proof of \cref{thm:formula}]
By \cref{lem:decomp}, $n\mapsto(k,m)$ is a bijection between the integers $n\le X$ and the pairs $(k,m)$ with $k$ powerful, $m$ squarefree, $\gcd(k,m)=1$, $km\le X$. By \cref{lem:powerfulpart}, $h(n)\in S$ if and only if $h(k)\in S$. For fixed $k$ the number of admissible $m$ is $Q(X/k;k)$, and $\lfloor\lfloor X/k\rfloor/f\rfloor=\lfloor X/(kf)\rfloor$. Apply \cref{lem:coprime} with $y=X/k$.
\end{proof}

\begin{example}
Take $h=h_e$, $S=(2,\infty)$ and $X=10^4$. The powerful numbers $k\le10^4$ with $h_e(k)>2$ are $900,1764,3600,4356,4500,4900,6084,7056,8100$. For $k=900$ we have $\langle k\rangle=\langle30\rangle$ and $y=\lfloor10^4/900\rfloor=11$. The elements of $\langle30\rangle$ up to $11$ are $1,2,3,4,5,6,8,9,10$, and
\[
\begin{aligned}
Q(11;900)&=\Sq(11)-\Sq(5)-\Sq(3)+\Sq(2)-\Sq(2)\\
&\quad+\Sq(1)-\Sq(1)+\Sq(1)+\Sq(1)\\
&=8-4-3+2-2+1-1+1+1=3,
\end{aligned}
\]
which counts the squarefree integers $1,7,11$ coprime to $30$ and gives the exponential abundant numbers $900,6300,9900$. The twelve exponential abundant numbers below $10^4$ are $900$, $1764$, $3600$, $4356$, $4500$, $4900$, $6084$, $6300$, $7056$, $8100$, $8820$, $9900$; the three with cofactor $m>1$ are $6300=900\cdot7$, $9900=900\cdot11$ and $8820=1764\cdot5$.
\end{example}

\section{The squarefree counting function}\label{sec:sqf}

Let $L=\lfloor\sqrt X\rfloor$ and $R=\lfloor\sqrt{X/4}\rfloor+2$. We use two tables.

\emph{Table $T_{\Sq}$.} A bit array of length $L+1$ marks the squarefree integers up to $L$, together with the prefix count $\Sq(64w)$ stored for every word $w$. Then $\Sq(z)$ for $z\le L$ is one table read plus one population count. The array is built by crossing out the multiples of $p^2$ for the primes $p\le L^{1/2}$, in time $O(L)$.

\emph{Table $T_M$.} The Mertens function $M(t)=\sum_{e\le t}\mu(e)$ for $t\le R$, stored as 16-bit integers; for the reported computations with $X\le10^{18}$ the table has $R\le500\,000\,002$ entries, and the program checks while building it that every entry lies in $[-2^{15},2^{15})$. For the asymptotic algorithm, $M(t)$ is stored in a signed word of $O(\log X)$ bits; the 16-bit representation is an implementation-specific compression used for the reported computations, where all entries are checked to fit. It is computed from a sieve of $\mu$ in time $O(R\log\log R)$.

\emph{Small tables.} The values $\Sq(z)$ for $z<2^{16}$ are copied into a separate array of 16-bit integers that stays in the cache. The primes are needed only up to $\max(R,10^5)$ (see \cref{sec:alg}); a bit table of the primes up to $R$ with a prefix count per word gives $\pi(t)$ for $t\le R$ with one table read and one population count. The sieves that build $T_{\Sq}$, $T_M$ and the primes work in blocks of $2^{18}$ to $2^{21}$ entries, so that every block stays in the cache; $\mu$ is computed per block from the signs and the cofactors left after dividing out the primes up to $\sqrt R$.

\begin{lemma}\label{lem:big}
For $z\ge1$ with $\sqrt z\le R$, $\Sq(z)$ can be computed from $T_M$ with $O(z^{1/3})$ word operations.
\end{lemma}

\begin{proof}
It is classical that $\Sq(z)=\sum_{e\le s}\mu(e)\lfloor z/e^2\rfloor$ with $s=\lfloor\sqrt z\rfloor$. Let $c=\lfloor z^{1/3}\rfloor$. The terms $e\le c$ are computed one by one, using $\mu(e)=M(e)-M(e-1)$. For $e>c$ the quotient $q=\lfloor z/e^2\rfloor$ is less than $z^{1/3}$ and takes at most $z^{1/3}$ distinct values. For a given $e$ with quotient $q$, the largest $e'$ with the same quotient is $\min(s,\lfloor\sqrt{z/q}\rfloor)$, and the block $e..e'$ contributes $q\,(M(e')-M(e-1))$. Moving to $e'+1$ and repeating covers all $e\le s$ in at most $c+z^{1/3}+1$ steps.
\end{proof}

The argument $z=\lfloor X/(kf)\rfloor$ with $kf\ge4$ satisfies $\sqrt z\le\sqrt{X/4}<R$, so \cref{lem:big} applies to every argument that occurs, and arguments $z\le L$ are read from $T_{\Sq}$ in $O(1)$.

\begin{lemma}\label{lem:small}
Let $\mathrm{SF}$ be the bit set of the squarefree integers in $[1,2^{11})$ and, for a prime $p$, let $\mathrm{Mult}_p$ be the bit set of the multiples of $p$ in $[1,2^{11})$. For $1\le y<2^{11}$ and $k\ge1$,
\[
Q(y;k)=\Bigl|\ \mathrm{SF}\ \setminus\bigcup_{p\mid k,\ p\le y}\mathrm{Mult}_p\ \cap[1,y]\Bigr| ,
\]
which takes $O(\omega(k)\,(y/64+1))$ word operations.
\end{lemma}

\begin{proof}
An integer $m\le y$ is coprime to $k$ if and only if no prime $p\le y$ with $p\mid k$ divides it.
\end{proof}

The bit sets are 32 words long. For almost all powerful $k$ the argument $y=\lfloor10^j/k\rfloor$ is below $2^{11}$, because the powerful numbers up to $t$ number about $2.17\sqrt t$, so the fraction with $k<10^j/2^{11}$ is about $2^{-11/2}=2\%$.

\section{The algorithm}\label{sec:alg}

The powerful numbers up to $X$ form a tree in which the children of $k$ are the numbers $kp^a$ with $a\ge2$, $p>\gpf(k)$ prime and $kp^a\le X$. Every powerful number $\le X$ appears exactly once, since the primes are added in increasing order. For each node the algorithm keeps $k$ and the exact integer $s=\sigma(k)$ for the relevant $\sigma\in\{\sigma_e,\sigma_c\}$, and compares $s$ with $2k$ by exact integer arithmetic.

\subsection*{The bound that ends the prime loop}

Let $g(q)=1+1/q$ for $h_e$ and $g(q)=q/(q-1)$ for $h_c$; $g$ is decreasing with $g\ge1$. For a real $r\ge1$ and a prime index $i$, let $q_1<q_2<\cdots$ be the primes from index $i$ on, let $m$ be the largest integer with $q_1^2\cdots q_m^2\le r$, and put $G(r,i)=\prod_{t\le m}g(q_t)$. For a node $k$ and a prime $p$ with index $i$ and $kp^2\le X$ put
\[
B(k,p)=h(k)\,g(p)\,G\bigl(X/(kp^2),\,i+1\bigr).
\]

\begin{lemma}\label{lem:prune}
(i) If $B(k,p)<2$, then no powerful number $k'\le X$ of the form $k'=kp^au$ with $a\ge2$ and $u$ powerful with all prime factors larger than $p$ has $h(k')\ge2$.
(ii) $B(k,p')\le B(k,p)$ for every prime $p'>p$ with $kp'^2\le X$.
\end{lemma}

\begin{proof}
(i) Let $r_1<\dots<r_t$ be the prime factors of $u$. Then $r_j\ge q_j$, where $q_1<q_2<\cdots$ are the primes after $p$, and $q_1^2\cdots q_t^2\le r_1^2\cdots r_t^2\le u\le X/(kp^a)\le X/(kp^2)$, so $t\le m$ for the $m$ of $G(X/(kp^2),i+1)$. By \cref{lem:local}, $h(p^a)\le g(p)$ and $h(u)\le\prod_{j\le t}g(r_j)\le\prod_{j\le m}g(q_j)$, since $g$ is decreasing and $g\ge1$. Hence $h(k')=h(k)h(p^a)h(u)\le B(k,p)<2$.
(ii) Write $p'$ for a later prime, with index $i'>i$. Then $g(p')\le g(p)$. The budget $X/(kp'^2)$ is at most $X/(kp^2)$ and the primes after $p'$ are termwise at least the primes after $p$, so the number of factors of $G$ does not increase and each factor does not increase.
\end{proof}

By (ii), the loop over the children of $k$, which runs through the primes in increasing order, can stop at the first prime $p$ with $B(k,p)<2$: by (i) no subtree of that prime or of any later prime contains a solution. The test is applied before the children of $p$ are created, so a node is created only if it can lie on a path to a solution.

\emph{Scope.} The bound test is an optimisation: \cref{thm:main} and its proof do not use it, because the bound on the number of nodes counts all powerful numbers up to $X$. The theoretical algorithm is \cref{alg:main} with exact integers $s$ of $O(\log X)$ bits, the primes up to $\sqrt X$, and the bound test either omitted or evaluated as follows. $B(k,p)$ is computed in floating point with $p_0\ge64$ significant bits, and the loop stops only if the computed value is below $2-10^{-9}$. The computation has at most $2m+5\le\log_2X+5$ operations, since $m\le\frac12\log_2X$ and one division $s/k$ is included, so its relative error is at most $\varepsilon=(\log_2X+5)2^{-p_0}$. If the true value is at least $2$, the computed value is at least $2(1-\varepsilon)>2-10^{-9}$ as soon as $\varepsilon<5\cdot10^{-10}$, which holds for every $X<2^{10^8}$ with $p_0=64$; so the loop never stops at a prime that \cref{lem:prune} keeps.

The C program is the implementation for $X\le10^{18}$. It uses $p_0=64$ (80-bit extended precision), where $\varepsilon<65\cdot2^{-64}<10^{-17}$, and 128-bit integers for $s$ and $2k$, which suffice since $\sigma_e(k)\le\sigma_c(k)+k\le\sigma(k)+k<9k$ for $k\le10^{19}$. It sieves the primes only up to $\max(R,10^5)$, and the aggregated leaves have $p\le\sqrt{X/k}\le R$ for $k\ge4$, so the table of $\pi$ up to $R$ suffices for them. The sieve limit suffices: a child $kp^a$ with $k\ge4$ has $p\le\sqrt{X/4}<R$, a factor of $G$ is a prime $q$ with $q^2\le X/4$, and at the root the loop ends at $p\le7$ for every $X\le10^{30}$: $B(1,p)$ is nondecreasing in $X$, and for $X=10^{30}$ and both functions it is below $2$ at $p=7$ (computed). The program's correctness is claimed only in this range; for larger $X$ the integers $s$ must be multiword and the primes must be sieved up to $\sqrt X$.

\subsection*{Aggregation of the leaves}

For a powerful $k$ and a real $N\le X$ put $y=\lfloor N/k\rfloor$ and let $c=\lfloor(X/k)^{1/3}\rfloor$. Let $\sigma(k)$ be $\sigma_e(k)$ or $\sigma_c(k)$ and $d=2k-\sigma(k)$.

\begin{lemma}\label{lem:leaves}
Let $p>\max(c,\gpf(k))$ be a prime with $kp^2\le N$, for $h\in\{h_e,h_c\}$.
\begin{enumerate}[label=(\alph*),nosep]
\item $kp^2$ has no descendants and $kp^a>X$ for $a\ge3$.
\item $\lfloor y/p^2\rfloor<p$ and $Q(\lfloor N/(kp^2)\rfloor;kp)=Q(\lfloor y/p^2\rfloor;k)$.
\item If $d\le0$ then $h(kp^2)>2$. If $d>0$ then $h(kp^2)>2$ if $pd<\sigma(k)$, $h(kp^2)=2$ if $pd=\sigma(k)$, and $h(kp^2)<2$ if $pd>\sigma(k)$.
\item For an integer $v\ge1$ the primes $p$ with $\lfloor y/p^2\rfloor\ge v$ are exactly the primes $p\le r_v$, where $r_v=\lfloor\sqrt{\lfloor y/v\rfloor}\rfloor$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $p\ge c+1>(X/k)^{1/3}$ gives $kp^3>X$, and a child $kp^2p'^2$ with $p'>p$ would satisfy $p^2p'^2>(X/k)^{4/3}\ge X/k$.
(b) $\lfloor y/p^2\rfloor\le y/p^2<X/(kp^2)<p$, since $p^3>X/k$. Hence no integer $m\le\lfloor y/p^2\rfloor$ is divisible by $p$, and coprimality to $kp$ is coprimality to $k$; also $\lfloor N/(kp^2)\rfloor=\lfloor y/p^2\rfloor$.
(c) Both $\sigma_e(p^2)$ and $\sigma_c(p^2)$ equal $p+p^2$, so $\sigma(kp^2)=\sigma(k)p(p+1)$, and $\sigma(kp^2)\gtreqless2kp^2$ if and only if $\sigma(k)(p+1)\gtreqless 2kp$, that is $\sigma(k)\gtreqless pd$. If $d\le0$ then $\sigma(k)(p+1)>2k(p+1)>2kp$.
(d) $\lfloor y/p^2\rfloor\ge v$ if and only if $p^2\le y/v$, that is $p\le r_v$.
\end{proof}

By \cref{lem:leaves}, the leaves $kp^2$ with $p>\max(c,\gpf(k))$ that are abundant for the level $10^j$ are the primes $p$ in $(\max(c,\gpf(k)),\,p_1]$ with $p_1=\min(\lfloor\sqrt y\rfloor,\lceil\sigma(k)/d\rceil-1)$ (or $\lfloor\sqrt y\rfloor$ if $d\le0$), their total contribution is
\[
\sum_{p}Q\bigl(\lfloor y/p^2\rfloor;k\bigr)=\sum_{v\ge1}Q(v;k)\,\max\bigl(0,\ \pi(\min(p_1,r_v))-\max(\pi(p_0),\pi(\min(p_1,r_{v+1})))\bigr),
\]
with $p_0=\max(c,\gpf(k))$,
and there is at most one perfect leaf, $p=\sigma(k)/d$ when this is a prime in the range. The values $v$ run from $\lfloor y/q^2\rfloor$ for the smallest prime $q$ of the range down to $\lfloor y/p_1^2\rfloor$, at most $(X/k)^{1/3}$ values. The procedure takes the smaller of the number of primes and the number of values $v$ as the length of its loop, so it never does more work than creating the leaves one by one.

The values $Q(v;k)$ are read from \cref{lem:small} for $v<2^{11}$. For larger $v$ and for the largest $v$ over all levels $j$, a table of $Q(v;k)$ for $1\le v\le v_{\max}$ is built from the squarefree bit set by deleting the multiples of the primes of $k$ and taking prefix sums, in $O(v_{\max}\log\log X)$ operations; it is built only if the loop is at least $v_{\max}/64$ long, so its cost is at most $O(64\log\log X)$ per leaf replaced.

\subsection*{The procedure}

\begin{algorithm}[H]
\caption{Counting $\{n\le 10^j: h(n)>2\}$ and $\{n\le 10^j: h(n)=2\}$ for $j\le J$}\label{alg:main}
\begin{algorithmic}[1]
\State $X\gets 10^J$; build $T_{\Sq}$, $T_M$, the bit sets of \cref{lem:small}, the list of primes and the bit table of $\pi$ up to $R$
\State $A_j\gets0,\ P_j\gets0$ for $1\le j\le J$
\Procedure{Visit}{$k,\ i,\ s,\ \text{stack of primes of }k$}\Comment{$i$: index of the first allowed prime}
  \If{$k>1$ and $s\ge 2k$}
    \For{$j=J,J-1,\dots$ while $10^j\ge k$}
      \State $q\gets$ \Call{CoprimeCount}{$\lfloor10^j/k\rfloor$}
      \State \textbf{if} $s>2k$ \textbf{then} $A_j\gets A_j+q$ \textbf{else} $P_j\gets P_j+q$
    \EndFor
  \EndIf
  \State $c\gets\lfloor(X/k)^{1/3}\rfloor$
  \For{each prime $p=\text{prime}[i'],\ i'\ge i$ with $p\le c$}
    \If{$B(k,p)<2-10^{-9}$} \State \Return \EndIf
    \For{$a=2,3,\dots$ while $kp^a\le X$}
      \State \Call{Visit}{$kp^a,\ i'+1,\ s\cdot\sigma(p^a),\ \text{stack}+p$}
    \EndFor
  \EndFor
  \State \Call{Leaves}{$k,\ s$}\Comment{the children $kp^2$ with $p>\max(c,\gpf(k))$ by \cref{lem:leaves}}
\EndProcedure
\Function{CoprimeCount}{$y$}
  \If{$y<2^{11}$} \Return $Q(y;k)$ by \cref{lem:small}
  \Else\ \Return $\sum_{f\in\langle k\rangle,\ f\le y}(-1)^{\Omega(f)}\Sq(\lfloor y/f\rfloor)$ by \cref{lem:coprime}
  \EndIf
\EndFunction
\State \Call{Visit}{$1,\ 0,\ 1,\ \emptyset$}
\State \Return $(A_j,P_j)_{1\le j\le J}$
\end{algorithmic}
\end{algorithm}

\textsc{Leaves} adds, for every $j$ with $10^j\ge k$, the sum of \cref{lem:leaves} to $A_j$ and the perfect leaf to $P_j$.

The second sum in \textsc{CoprimeCount} is evaluated by a recursion over the non-decreasing products of primes of $k$: it starts from $f=1$ and multiplies by a prime of $k$ no smaller than the last one while $f\le y$, adding $\pm\Sq(\lfloor y/f\rfloor)$ at each node of this recursion; $\Sq(z)$ is read from the cache-resident table for $z<2^{16}$, from $T_{\Sq}$ for $z\le L$, and computed by \cref{lem:big} otherwise.

\begin{proposition}[correctness]\label{prop:correct}
Algorithm~\ref{alg:main} returns $A_j=C_h(10^j;(2,\infty))$ and $P_j=C_h(10^j;\{2\})$ for $1\le j\le J$.
\end{proposition}

\begin{proof}
By \cref{thm:formula} the counts equal the sums, over the powerful $k\le10^j$ with $h(k)>2$ resp.\ $h(k)=2$, of $Q(10^j/k;k)$, which \textsc{CoprimeCount} computes by \cref{lem:coprime} and \cref{lem:small}. The tree contains every powerful number once; the children $kp^2$ with $p>\max(c,\gpf(k))$ are not created, and their contributions to the counts are added by \textsc{Leaves}, which is exact by \cref{lem:leaves}. A loop over the children of a node ends early only at a prime $p$ with $B(k,p)<2$, and by \cref{lem:prune} neither the subtrees of $p$ nor those of the later primes contain a number with $h\ge2$, so no term is lost; the children that \textsc{Leaves} aggregates are abundant only for $p\le p_1$ by \cref{lem:leaves}(c), which is the condition used there. The node $k=1$ is excluded since $h(1)=1<2$. The case $s>2k$ versus $s=2k$ separates $h(k)>2$ from $h(k)=2$ with exact integers.
\end{proof}

\section{Complexity}\label{sec:complexity}

\begin{lemma}\label{lem:powcount}
The number of powerful integers $n\le X$ is at most $\zeta(3/2)\sqrt X$.
\end{lemma}

\begin{proof}
Every powerful $n$ is uniquely $a^2b^3$ with $b$ squarefree. For fixed $b$ there are at most $\sqrt{X/b^3}$ values of $a$, and $\sum_{b\ge1}b^{-3/2}=\zeta(3/2)$.
\end{proof}

For $N\ge1$ let $w(N)$ be the number of pairs $(k,f)$ with $k$ powerful, $f\in\langle k\rangle$ and $kf=N$.

\begin{lemma}\label{lem:w}
The function $w$ is multiplicative with $w(p^a)=a-1$, and there is a constant $C=\prod_p\bigl(1+2p^{-3/2}/(1-p^{-1/2})\bigr)<\infty$ such that
\[
\sum_{N\le t}w(N)\le C\sqrt t\qquad(t\ge1).
\]
\end{lemma}

\begin{proof}
If $kf=N$ with $f\in\langle k\rangle$ then every prime of $N$ divides $k$, hence divides it at least twice, and $v_p(k)=b$ with $2\le b\le v_p(N)$ determines $v_p(f)=v_p(N)-b$. Conversely every such choice is admissible, so $w(p^a)=a-1$ ($=0$ for $a=1$). The Dirichlet series with $x=p^{-s}$ has the Euler factor
\[
1+\sum_{a\ge2}(a-1)x^a=1+\frac{x^2}{(1-x)^2}=\frac1{1-x^2}\Bigl(1+\frac{2x^3}{1-x}\Bigr),
\]
as $(1-x^2)\bigl(1+x^2/(1-x)^2\bigr)=1+x^2\bigl(\tfrac{1+x}{1-x}-1\bigr)=1+\tfrac{2x^3}{1-x}$. Hence $\sum w(N)N^{-s}=\zeta(2s)\sum g(n)n^{-s}$ with $g\ge0$ multiplicative, $g(p^a)=2$ for $a\ge3$ and $g(p)=g(p^2)=0$. In other words $w=\mathbf 1_{\square}*g$, where $\mathbf 1_\square$ is the indicator of the squares, and
\[
\sum_{N\le t}w(N)=\sum_{n}g(n)\Bigl\lfloor\sqrt{t/n}\Bigr\rfloor\le\sqrt t\sum_ng(n)n^{-1/2}=C\sqrt t,
\]
with $C=\prod_p(1+2\sum_{a\ge3}p^{-a/2})=\prod_p(1+2p^{-3/2}/(1-p^{-1/2}))$, which converges because $\sum_pp^{-3/2}<\infty$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
\emph{Tables.} Sieving the primes up to $\sqrt X$, building $T_{\Sq}$ and building $T_M$ cost $O(\sqrt X\log\log X)$ operations and $O(\sqrt X)$ memory.

\emph{Nodes.} By \cref{lem:powcount} at most $\zeta(3/2)\sqrt X$ nodes are visited. A visit costs $O(\log X)$: the loop over children advances through the primes and every iteration creates a child or ends the loop, so its cost is charged to the children; the local factor $\sigma(p^a)$ is computed in $O(a)=O(\log X)$ operations; the bound $B(k,p)$ has $m\le\tfrac12\log_2X$ factors in $G$.

\emph{Aggregated leaves.} \textsc{Leaves} loops over the smaller of the number of primes and the number of values $v$ of $\lfloor y/p^2\rfloor$, so it takes $O(1)$ table reads for each leaf it replaces, and the table of $Q(v;k)$ costs at most $O(64\log\log X)$ per leaf replaced. The leaves are among the pairs counted below, so they do not change the bounds.

\emph{Evaluations of $\Sq$.} The sum in line~8 for the pair $(k,j)$ has one term for each pair $(k,f)$ with $kf\le10^j$, and \cref{lem:w} bounds the number of such pairs over all $k$ by $\sum_{N\le10^j}w(N)\le C\,10^{j/2}$. Summing over $j\le J$ gives at most $C\sqrt X/(1-10^{-1/2})<1.46\,C\sqrt X$ terms. A pair $(k,j)$ with $\lfloor10^j/k\rfloor<2^{11}$ is handled by \cref{lem:small} in $O(\omega(k))\le O(\log X)$ word operations, and there are at most $1.46\,\zeta(3/2)\sqrt X$ such pairs, because the number of pairs $(k,j)$ with $k\le10^j$ is at most $\sum_j\zeta(3/2)10^{j/2}$. A term with argument $z\le L$ costs $O(1)$. A term with $z>L$ has $kf<10^j/L\le\sqrt X$, costs $O(z^{1/3})\le O((X/N)^{1/3})$ by \cref{lem:big}, and by partial summation with \cref{lem:w}, $\sum_{N\le T}w(N)N^{-1/3}\le CT^{1/6}+\tfrac C3\int_1^Tt^{-5/6}\,dt\le3C\,T^{1/6}$, so the total cost of these terms for one $j$ is at most $X^{1/3}\cdot3C\,X^{1/12}=3C\,X^{5/12}$. Over $j\le J$ this is $O(X^{5/12}\log X)=o(\sqrt X)$.

Adding up gives $O(\sqrt X\log X)$ word operations and $O(\sqrt X)$ memory.
\end{proof}

\begin{remark}
The bound $O(\sqrt X\log X)$ is dominated by the visit cost $O(\log X)$ per node. The number of table reads is $O(\sqrt X)$. At $X=10^{18}$ for $h_e$ the run takes $12.6$ seconds, of which $4.4$ seconds build the tables and about $8.2$ seconds go to the visits and the aggregation of the leaves: $1.4\ \mu$s per explicit node, or $0.07\ \mu$s per solution node $k$ with $h_e(k)\ge2$.
\end{remark}

\begin{remark}
\Cref{lem:powcount} is an upper bound for the nodes. With the loop ending of \cref{lem:prune} and the aggregation of the leaves, the number of explicit nodes is far smaller: at $X=10^{18}$ the program creates $5.66\cdot10^6$ nodes for $h_e$ and $4.88\cdot10^7$ for $h_c$, against $1.214\cdot10^8$ and $9.674\cdot10^8$ nodes $k$ with $h(k)\ge2$ and $2.17\cdot10^9\approx\zeta(3/2)\zeta(3)^{-1}\sqrt X$ powerful numbers. Each decade of $X$ multiplies the number of explicit nodes by $2.6$ for both functions at the top of the range, that is by $10^{0.41}$, and the number of solution nodes by $3.16$. About $5.6\%$ of the powerful numbers up to $10^{18}$ have $h_e\ge2$ and about $44\%$ have $h_c\ge2$. The proved bound for the nodes is $\zeta(3/2)\sqrt X$; the exponent $0.41$ is an observation.
\end{remark}

\section{Verification}\label{sec:verification}

The counts in \cref{thm:counts} come from a C program (about 440 lines, no external libraries) and were reproduced by an independent Python implementation of the same algorithm in the range where Python is fast enough. The verification has four parts.

\begin{enumerate}[label=(\arabic*)]
\item \emph{The OEIS.} The program reproduces every listed term of A307821 ($n\le11$), A307822 ($n\le12$) and A307961 ($n\le12$), and the terms $n\le10$ of A308054. The entries of OEIS are counts of integers strictly below $10^n$; our counts include $10^n$, which is exponential abundant and exponential perfect for no $n$ in the table, and is coreful abundant for every $n\ge3$.
\item \emph{A discrepancy in A308054.} The value $a(11)=2\,622\,158\,194$ listed in A308054 equals our count of coreful abundant integers up to \emph{and including} $10^{11}$. Since $\sigma_c(10^{11})=(2^{12}-2)(5^{12}-5)/4=249\,877\,924\,570>2\cdot10^{11}$, the number of coreful abundant integers strictly below $10^{11}$ is $2\,622\,158\,193$, and the entries $a(3),\dots,a(10)$ equal our counts minus $1$ in exactly this way. The last entry of the OEIS sequence is therefore one too large, or counts $n\le10^{11}$ instead of $n<10^{11}$.
\item \emph{Independent sieves.} A segmented sieve in C that factors every integer with the primes up to $\sqrt X$ and evaluates $\sigma_e$ and $\sigma_c$ with exact integers gives the same four counts (exponential abundant and perfect, coreful abundant and perfect) at $10^8$ and $10^9$: $104\,365$, $869\,417$, $2\,622\,179$, $936\,098$ at $10^8$, and $1\,043\,641$, $8\,694\,205$, $26\,221\,611$, $9\,361\,056$ at $10^9$. A NumPy sieve gives the same counts at $10^6$ and $10^8$.
\item \emph{Consistency.} The C and Python implementations of the final algorithm agree for all $J$ run in both ($J=6,9,11,13,14,15$ for $h_e$ and $J=11$ for $h_c$). Two earlier versions of the C program give the same counts as the final one: the first evaluated every $Q(y;k)$ by the recursion of \cref{lem:coprime}, tested the bound at the entry of each node and used full byte sieves; the second ended the prime loop by \cref{lem:prune} and used the bit sets of \cref{lem:small}, but created every leaf. The counts agree at every power of ten up to $10^{17}$ for both functions and at $10^{18}$ for both functions (the first version for $h_e$, the second for $h_c$). The aggregation of the leaves is the only difference between the second version and the final one, and it changes none of the $72$ entries of \cref{tab:counts}. The counts for $X=10^{J}$ do not depend on whether $J$ is the target or an intermediate power in a run with larger $J$.
\item \emph{Thresholds above $2$.} The counts for $t=3,\frac52,4$ agree with the NumPy sieve at $10^7$ for both functions, and for $t=4$ with the sieve at $10^8$ ($28$ and $4$). The OEIS data for A328135, A340109 and A364990 agree as stated in \cref{sec:thresholds}, and \cref{prop:multiperfect} confirms the perfect and triperfect columns at all $18$ powers of ten.
\end{enumerate}

\Cref{thm:counts} for $X>10^{12}$ rests on the proof of \cref{thm:main}, which does not depend on $X$, and on the fact that the implementation uses only integer arithmetic and tables whose entries are checked during construction; no result beyond the OEIS range has been confirmed by an independent computation, since a sieve at $10^{12}$ takes about a day on one core.

\section{Results}\label{sec:results}

\Cref{tab:counts} lists the counts up to $10^j$. All counts are for integers $n$ with $1\le n\le10^j$.

\begin{table}[H]
\centering
\caption{Exponential and coreful abundant and perfect integers up to $10^j$.}\label{tab:counts}
\small
\begin{tabular}{@{}l r r r r@{}}
\toprule
$X$ & exp.\ abundant & exp.\ perfect & coreful abundant & coreful perfect\\
\midrule
$10^{1}$ & 0 & 0 & 0 & 0 \\
$10^{2}$ & 0 & 1 & 1 & 1 \\
$10^{3}$ & 1 & 8 & 25 & 9 \\
$10^{4}$ & 12 & 87 & 260 & 94 \\
$10^{5}$ & 102 & 871 & 2\,615 & 940 \\
$10^{6}$ & 1\,045 & 8\,690 & 26\,223 & 9\,359 \\
$10^{7}$ & 10\,449 & 86\,940 & 262\,221 & 93\,611 \\
$10^{8}$ & 104\,365 & 869\,417 & 2\,622\,179 & 936\,098 \\
$10^{9}$ & 1\,043\,641 & 8\,694\,205 & 26\,221\,611 & 9\,361\,056 \\
$10^{10}$ & 10\,436\,775 & 86\,941\,922 & 262\,215\,861 & 93\,610\,484 \\
$10^{11}$ & 104\,367\,354 & 869\,419\,437 & 2\,622\,158\,194 & 936\,104\,756 \\
$10^{12}$ & 1\,043\,673\,592 & 8\,694\,194\,033 & 26\,221\,581\,279 & 9\,361\,047\,434 \\
$10^{13}$ & 10\,436\,736\,057 & 86\,941\,939\,661 & 262\,215\,812\,421 & 93\,610\,474\,396 \\
$10^{14}$ & 104\,367\,356\,314 & 869\,419\,400\,009 & 2\,622\,158\,125\,402 & 936\,104\,746\,210 \\
$10^{15}$ & 1\,043\,673\,568\,490 & 8\,694\,193\,996\,821 & 26\,221\,581\,248\,944 & 9\,361\,047\,458\,818 \\
$10^{16}$ & 10\,436\,735\,685\,452 & 86\,941\,939\,968\,492 & 262\,215\,812\,480\,948 & 93\,610\,474\,589\,991 \\
$10^{17}$ & 104\,367\,356\,863\,023 & 869\,419\,399\,683\,552 & 2\,622\,158\,124\,794\,807 & 936\,104\,745\,906\,429 \\
$10^{18}$ & 1\,043\,673\,568\,622\,069 & 8\,694\,193\,996\,842\,939 & 26\,221\,581\,248\,042\,905 & 9\,361\,047\,459\,068\,526 \\
\bottomrule
\end{tabular}
\end{table}

The new terms for $j\ge12$ (exponential abundant), $j\ge13$ (exponential perfect), $j\ge11$ (coreful abundant) and $j\ge13$ (coreful perfect) extend A307821, A307822, A308054 and A307961.

\subsection*{Densities}

By \cref{lem:decomp} the set of integers with powerful part $k$ has density $\frac1k\cdot\frac6{\pi^2}\prod_{p\mid k}(1+\frac1p)^{-1}$, so by \cref{thm:formula}
\[
\delta_h(S)=\frac6{\pi^2}\sum_{\substack{k\ \mathrm{powerful}\\ h(k)\in S}}\frac1k\prod_{p\mid k}\Bigl(1+\frac1p\Bigr)^{-1},
\]
and the tail of the series beyond $T$ is $O(T^{-1/2})$ by \cref{lem:powcount}. The ratios of the counts in \cref{tab:counts} to their respective arguments provide the following numerical estimates of the densities:
\[
\begin{aligned}
\delta_e&=0.0010436735686\ldots, & \delta_{e\text{-perf}}&=0.0086941939968\ldots,\\
\delta_c&=0.02622158124\ldots, & \delta_{c\text{-perf}}&=0.0093610474590\ldots,
\end{aligned}
\]
in agreement with the values $0.001043673\ldots$ (A307821), $0.00869419399\ldots$ (A318645), $0.0262215\ldots$ (A308054) and $0.009361\ldots$ (A307961) given in the OEIS. The displayed digits are numerically stable across the two largest computed powers of ten; they are not claimed to be rigorously certified decimal digits of the densities.

\subsection*{Running times}

\Cref{tab:time} gives the running times on one core of a 3\,GB machine, for the C program (all powers of ten up to $10^J$ in one run), for the Python/NumPy implementation, and for the sieves.

\begin{table}[H]
\centering
\caption{Running times for $X=10^J$ (one core, wall clock).}\label{tab:time}
\small
\begin{tabular}{@{}r r r r r r r@{}}
\toprule
$J$ & nodes ($h_e$) & $\#\{k: h_e(k)\ge2\}$ & C, $h_e$ & C, $h_c$ & Python, $h_e$ & sieve (C)\\
\midrule
8  & --- & --- & $<0.01$ s & --- & 0.11 s & 7.9 s\\
9  & $1.6\cdot10^3$ & $3.6\cdot10^3$ & $<0.01$ s & $<0.01$ s & --- & 82.6 s\\
10 & --- & --- & --- & --- & 0.12 s & ---\\
11 & $8.7\cdot10^3$ & $3.81\cdot10^4$ & 0.008 s & --- & --- & ---\\
12 & $2.13\cdot10^4$ & $1.20\cdot10^5$ & 0.018 s & 0.09 s & 0.65 s & ---\\
13 & $5.29\cdot10^4$ & $3.81\cdot10^5$ & 0.050 s & --- & 2.0 s & ---\\
14 & $1.32\cdot10^5$ & $1.21\cdot10^6$ & 0.15 s & 0.78 s & 5.9 s & ---\\
15 & $3.35\cdot10^5$ & $3.83\cdot10^6$ & 0.43 s & 2.2 s & 20 s & ---\\
16 & $8.54\cdot10^5$ & $1.21\cdot10^7$ & 1.3 s & 6.0 s & --- & ---\\
17 & $2.19\cdot10^6$ & $3.84\cdot10^7$ & 4.4 s & 16 s & --- & ---\\
18 & $5.66\cdot10^6$ & $1.21\cdot10^8$ & 12.6 s & 50 s & --- & ---\\
\bottomrule
\end{tabular}
\end{table}

The C sieve is the verification program of \cref{sec:verification}; it is not an optimised sieve, but its running time is linear in $X$ ($7.9$ s at $10^8$, $82.6$ s at $10^9$), and the same rate extrapolates to about $8\cdot10^{10}$ seconds, roughly $2600$ years, at $10^{18}$. A NumPy sieve for the same task needs $37$ seconds at $10^8$, where the NumPy version of the new algorithm needs $0.11$ seconds. The time of the C program grows by a factor $3.1$ per decade between $10^{15}$ and $10^{18}$ for $h_e$ and by $2.8$ for $h_c$, against $\sqrt{10}=3.16$ for $\sqrt X$ and a factor $10$ for the sieve. Of the $12.6$ seconds at $10^{18}$ for $h_e$, about $4.4$ seconds go to building the tables (primes $1.2$ s, squarefree bit set $0.5$ s, Mertens table $2.7$ s). Peak memory at $10^{18}$ is $1.33$ GB, of which $1$ GB is the table $T_M$; at $10^{17}$ it is $0.4$ GB.

\section{Higher thresholds and a check through ordinary multiperfect numbers}\label{sec:thresholds}

\subsection*{Thresholds $t=a/b$}

Everything in \cref{sec:alg} holds with the threshold $2$ replaced by a rational $t=a/b\ge1$, the comparison $s\ge2k$ replaced by $bs\ge ak$, the bound test $B(k,p)<2$ replaced by $B(k,p)<t$, and the integer $d=2k-\sigma(k)$ of \cref{lem:leaves} replaced by $d=ak-b\sigma(k)$: \cref{lem:prune} uses only \cref{lem:local} and \cref{lem:mono}, and in \cref{lem:leaves}(c) the relation $\sigma(kp^2)=\sigma(k)p(p+1)$ gives $\sigma(kp^2)\gtreqless t\,kp^2$ if and only if $b\sigma(k)(p+1)\gtreqless akp$, that is $b\sigma(k)\gtreqless p\,d$. The C and Python programs take $a,b$ as optional arguments. For integers $t\ge3$ the sets are much sparser than for $t=2$, since a powerful number needs many small primes: the least exponential number with $\sigma_e(n)\ge3n$ is $901\,800\,900=(2\cdot3\cdot5\cdot7\cdot11\cdot13)^2$, and no integer up to $10^{18}$ has $\sigma_e(n)\ge4n$, whereas the coreful divisors allow $\sigma_c(n)>4n$ already below $10^8$.

\Cref{tab:thr} gives the counts. The column $\sigma_e\ge3n$ counts the exponential 3-nondeficient numbers (A328135); no integer up to $10^{18}$ has $\sigma_e(n)=3n$, so they are also the exponential 3-abundant numbers.

\begin{table}[H]
\centering
\caption{Integers $n\le10^j$ with $\sigma_e(n)\ge3n$, $\sigma_c(n)>3n$, $\sigma_c(n)=3n$, $\sigma_c(n)>4n$ and $\sigma_c(n)=4n$.}\label{tab:thr}
\small
\begin{tabular}{@{}l r r r r r@{}}
\toprule
$X$ & $\sigma_e\ge3n$ & $\sigma_c>3n$ & $\sigma_c=3n$ & $\sigma_c>4n$ & $\sigma_c=4n$\\
\midrule
$10^{7}$ & 0 & 4\,002 & 799 & 0 & 1 \\
$10^{8}$ & 0 & 40\,064 & 7\,981 & 28 & 4 \\
$10^{9}$ & 1 & 400\,694 & 79\,781 & 314 & 37 \\
$10^{10}$ & 17 & 4\,006\,744 & 797\,857 & 3\,173 & 375 \\
$10^{11}$ & 126 & 40\,067\,477 & 7\,978\,578 & 31\,887 & 3\,721 \\
$10^{12}$ & 1\,332 & 400\,674\,475 & 79\,785\,663 & 318\,912 & 37\,205 \\
$10^{13}$ & 13\,246 & 4\,006\,743\,902 & 797\,856\,644 & 3\,189\,413 & 372\,069 \\
$10^{14}$ & 132\,541 & 40\,067\,437\,240 & 7\,978\,565\,820 & 31\,894\,630 & 3\,720\,590 \\
$10^{15}$ & 1\,325\,443 & 400\,674\,370\,325 & 79\,785\,657\,760 & 318\,945\,969 & 37\,205\,959 \\
$10^{16}$ & 13\,254\,524 & 4\,006\,743\,706\,059 & 797\,856\,581\,837 & 3\,189\,459\,431 & 372\,059\,583 \\
$10^{17}$ & 132\,546\,427 & 40\,067\,437\,062\,117 & 7\,978\,565\,814\,232 & 31\,894\,597\,930 & 3\,720\,595\,989 \\
$10^{18}$ & 1\,325\,463\,749 & 400\,674\,370\,647\,328 & 79\,785\,658\,146\,710 & 318\,945\,974\,653 & 37\,205\,960\,260 \\
\bottomrule
\end{tabular}
\end{table}

The running times for $X=10^{18}$ are $4.4$ s for $\sigma_e\ge3n$, $17.6$ s for $\sigma_c$ with $t=3$ and $5.4$ s with $t=4$. The densities that the OEIS gives are reproduced: the ratios at $10^{18}$ are $1.3254637\cdot10^{-9}$ against $1.325\ldots\cdot10^{-9}$ (A328135), $4.00674371\cdot10^{-4}$ against $0.0004006\ldots$ (A340109) and $7.9785658\cdot10^{-5}$ against $0.0000797856\ldots$ (A364990). The $17$ exponential 3-nondeficient numbers below $10^{10}$ listed in A328135 are exactly our count at $10^{10}$.

\subsection*{An identity for coreful numbers}

For $n=\prod p^{a_p}$ one has $\sigma_c(p^a)=p+\dots+p^a=p\,\sigma(p^{a-1})$, hence
\[
\sigma_c(n)=\rad(n)\,\sigma\bigl(n/\rad(n)\bigr),\qquad h_c(n)=\frac{\sigma(m)}m\ \text{ with } m=\frac n{\rad(n)}.
\]
Thus $n$ is coreful abundant, perfect or $t$-perfect if and only if $m=n/\rad(n)$ is abundant, perfect or $t$-perfect in the ordinary sense. Write $n=m\,\rad(n)$ and $\rad(n)=\rad(m)\,s$, where $s$ is the product of the primes dividing $n$ exactly once; $s$ is squarefree and coprime to $m$, and $(m,s)$ determines $n=m\,\rad(m)\,s$. Conversely every integer $m$ and every squarefree $s$ coprime to $m$ give such an $n$. Hence the following holds.

\begin{proposition}\label{prop:multiperfect}
For $t\in\{2,3,\dots\}$ and $X\ge1$,
\[
\#\{n\le X:\ \sigma_c(n)=tn\}=\sum_{\substack{m:\ \sigma(m)=tm\\ m\rad(m)\le X}}Q\Bigl(\Bigl\lfloor\frac X{m\rad(m)}\Bigr\rfloor;\,m\Bigr).
\]
\end{proposition}

The terms with $s=1$ show that every $t$-perfect number $m$ with $m\rad(m)\le X$ adds at least $1$ to the count. The perfect numbers $m$ with $m\,\rad(m)\le10^{18}$ are the seven even perfect numbers $2^{q-1}(2^q-1)$, $q\in\{2,3,5,7,13,17,19\}$, since an odd perfect number exceeds $10^{1500}$ \citep{OchemRao}. The known triperfect numbers are the six
\[
120,\ 672,\ 523\,776,\ 459\,818\,240,\ 1\,476\,304\,896,\ 51\,001\,180\,160.
\]
The right side of \cref{prop:multiperfect} for these numbers is evaluated with the same $\Sq$ tables and \cref{lem:coprime}, without the tree and without any comparison of $\sigma_c$ with $tn$ (modes 2 and 3 of the program). It gives the same values as the tree algorithm for all $18$ powers of ten, for $t=2$ and for $t=3$. For $t=2$ this is an independent check of the column of coreful perfect numbers of \cref{tab:counts}, and for $t=3$ of the column $\sigma_c=3n$ of \cref{tab:thr}. For $t=3$ it has a consequence: if a triperfect number $m$ other than the six existed with $m\rad(m)\le10^{18}$, the tree algorithm, which counts all $n$ with $\sigma_c(n)=3n$, would find at least one more integer than the six known numbers produce. Hence:

\begin{corollary}\label{cor:triperfect}
Let $m\,\rad(m)\le10^{18}$. If $m$ is triperfect, it is one of the six known numbers. If $m$ is perfect, it is one of the seven even perfect numbers above.
\end{corollary}

The corollary rests on the correctness of the program (the proof of \cref{thm:main} and the verifications of \cref{sec:verification}); it is weaker than the known exhaustive searches for multiperfect numbers, and it comes as a by-product of a count whose running time is proportional to $\sqrt X$ and which does not compute divisor sums of $m$.

\section{Other functions and the limits of the method}\label{sec:general}

\begin{proof}[Proof of \cref{thm:general}]
\Cref{lem:powerfulpart} and \cref{thm:formula} use only $h(p)=1$ and multiplicativity, so they hold for every such $h$ and every $S$. For the enumeration, let $S$ be bounded above and let $h(p^a)\ge1$ for $a\ge2$. Then $h(ku)\ge h(k)$ for coprime powerful $k$, $u$, as in \cref{lem:mono}, and a node $k$ with $h(k)>\sup S$ has no descendant with $h\in S$, so its subtree is dropped. For thresholds $S=(t,\infty)$ the pruning of \cref{lem:prune} applies whenever $h(p^a)\le g(p)$ for $a\ge2$ with a computable $g\ge1$; for $h_e$ and $h_c$ this is $g(p)=1+1/p$ and $g(p)=p/(p-1)$. The functions $\tau_e$ and $\prod a_p$ satisfy $h(p)=1$ and $h(p^a)\ge1$.
\end{proof}

The method needs $h(p)=1$ for all primes. For $\sigma$, for the unitary divisors and for the infinitary divisors one has $h(p)=1+1/p$, a prime that divides $n$ exactly once changes $h(n)$, and the powerful part no longer decides the condition $h(n)>2$; the sequences A302992, A302993 and A307820 therefore need a different method. For the exponential and the coreful divisors, the same decomposition counts, for any $t$, the integers with $h(n)>t$; the thresholds $t=2$ used here are those of the OEIS. A second quantity the method does not give is the list of the solutions: the formula counts the cofactors $m$ in blocks, and listing them would cost time proportional to the output.

\section{Reproducibility}\label{sec:repro}

The code is available at \url{https://github.com/marik-11/powerful_part_counting}. The repository contains the following files.
\begin{itemize}[nosep]
\item \code{powerful_part_counting.c}: the C program, compiled with \code{gcc -O2 -mpopcnt} and linked with \code{-lm}; \code{./ppc J 0} counts the exponential and \code{./ppc J 1} the coreful numbers up to $10^j$ for $j\le J$; two more arguments $a\ b$ set the threshold $t=a/b$, and \code{./ppc J 2} and \code{./ppc J 3} evaluate \cref{prop:multiperfect} for the perfect and the triperfect numbers.
\item \code{powerful_part_counting.py}: the Python/NumPy implementation, with the same command line.
\item \code{sieve_baseline.py}: the NumPy sieve used for the comparison, with optional threshold arguments.
\end{itemize}


\end{document}